\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Low-Rank Cutting Planes versus Local Exclusion Sharing on Regular Exact Cover},
  pdfauthor={Uladzislau Artsemyeu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\cl}{\operatorname{CG}}
\newcommand{\bad}{\mathcal B}
\newcommand{\safe}{\mathcal S}
\newcommand{\pats}{\mathcal P}
\newcommand{\stars}{\operatorname{st}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\setlist{itemsep=2pt,topsep=5pt}
\begin{document}
\begin{center}
{\LARGE\bfseries Low-Rank Cutting Planes versus Local\\[4pt]
Exclusion Sharing on Regular Exact Cover\par}
\vspace{12pt}
{\large Uladzislau Artsemyeu}\\[3pt]
{\small Independent researcher}
\end{center}
\begin{abstract}
We construct unsatisfiable exact-cover instances with $N$ distinct triples in which each element occurs three times. Two rounds of Chv\'atal--Gomory cuts suffice to refute the incidence equations with box constraints. On the same instances, sharing forbidden partial assignments of width $d=\Omega(N/\log N)$ fails to yield a refutation even after arbitrarily many rounds. Each probe may use degree-$2d$ polynomial calculus over any field, positive semidefinite local moments, or signed integer local moments. We also obtain a level-$d$ strong SDP+AIP solution. The construction couples two modular flows through a common set of switches. Moving defects away from inspected vertices permits two different repairs of every probe in a stable set. Fourier analysis supplies an invariant for polynomial calculus and positive moment matrices whose coprime denominators yield signed integer witnesses. A binary encoding preserves the local interpretation and makes both modular totals available as linear identities after one round of cuts.
\end{abstract}

\section{Introduction}

A failed partial assignment can be useful to several proof methods at once.
For example, after a calculation in characteristic two rules out a pattern,
a solver working over the rationals can forbid the same pattern without
translating the calculation. How much does unlimited repetition of this
exchange buy when the methods also have access to positivity and integrality?

We study this question on systems of positive exact-one triples.
Each column is a Boolean variable and each row asks for exactly one
of its three columns. Each column occurs in three rows and no two
columns have the same set of rows. Equivalently, we seek an exact cover
by distinct triples in a 3-regular 3-uniform hypergraph. Write $N$ for
the number of columns, equal by incidence counting to the number of rows.

\begin{theorem}\label{thm:main}
For every integer $d\ge 3$ there exists such an instance with
$N=\Theta(d\log d)$ and the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The second Chv\'atal--Gomory closure of its incidence relaxation
with unit box constraints is empty.
\item No finite history of width-$d$ exclusions as defined in
Section~\ref{sec:tests} refutes the instance. Probes may use polynomial
calculus of degree at most $2d$ over an independently chosen field,
a rational nonnegative positive semidefinite moment matrix test, or a
signed integer moment test.
\item There is a common positive matrix with supported conditioned
integer witnesses in the sense of Definition~\ref{def:joint}. In particular
the instance has a strong SDP+AIP solution at level $d$ in the convention
of Chan and Ng~\cite[Section 3]{CN}.
\end{enumerate}
\end{theorem}

The separation concerns the information communicated between tests. A
probe may use every earlier exclusion, including exclusions obtained by
a different test. It can communicate a failed assignment on at most $d$
columns. The theorem leaves open what can be done by transmitting general
polynomial identities or inequalities. The parameter is the number of
columns, so the resulting width is $\Omega(N/\log N)$. We make no
claim about the time to find the cuts from an unlabelled instance.

\paragraph{The obstruction.}
Let $T$ count the active switches among $2k$ available switches, and let
$q=k+1$ be odd. Two flow layers require
\[
 T\equiv k+1\pmod 2,\qquad T\equiv k\pmod q.
\]
The second condition forces $T=k$ in the interval $[0,2k]$. The first
forbids that value. Locally, either condition can be made exact while
leaving a single movable defect in the other layer. The choice of layer
is allowed to depend on the field. For the moment tests we use both
choices together. A global cutting-plane argument can instead add the
two layers with integer multipliers and force an integer affine form
strictly between zero and one.

The central encoding issue is that a Boolean simulation of modular
addition can destroy the linear identity used by the cuts. We encode
one digit at a time using local tables with explicit marginals and a
shared small quotient. Each table gives a linear identity even at
fractional points. We then regularize the occurrences by a gadget whose
ports are equal already over the reals. All auxiliary columns retain a
single vertex that determines their values.

\paragraph{Context and provenance.}
Buss, Grigoriev, Impagliazzo and Pitassi~\cite{BGIP} established
characteristic-sensitive polynomial-calculus lower bounds for Tseitin
and counting principles. Grigoriev~\cite{Gri} proved degree lower bounds
for parity in Positivstellensatz calculus. Our use of local characters
and potential differences belongs to this line of work.
Lichter and Pago~\cite[Sections 4--5]{LP} combine Tseitin systems over
two coprime alphabets via an or-construction for affine relaxations.
We use a shared switch count, which permits both repairs after a probe
and gives a rank bound by an integer combination of the two totals.

Chan, Ng and Peng~\cite{CNP} prove linear-level bounds for LP+AIP
and SDP+AIP on random CSPs. Chan and Ng~\cite{CN} develop the
conditioning framework used here and give further linear-level lower
bounds. Their work on universal abelian embeddings~\cite{CN2} includes
a linear-level SDP+AIP lower bound for a tractable CSP. Conneryd,
Ghannane and Pang~\cite{CGP} transfer algebraic lower bounds to
hierarchies using pseudo-reduction operators. Our quantitative claim
concerns the simultaneous tests and the rank of the \emph{same}
regular incidence system. No improvement on those linear levels in
their respective settings is intended.

An earlier Lean development by the author in CSLib Frontier~\cite{Frontier}
proves the exclusion and joint-support conclusions for a grid construction
of size $O(d^4)$. Here we give a self-contained argument using sparse
graphs, a binary encoding and a different regularization. The change
to the encoding is important for the cutting-planes result.
Theorem~\ref{thm:main} and Corollary~\ref{cor:condition} are checked
end to end in Lean~4~\cite{FrontierRank}. Section~\ref{sec:lean} states
the formal theorem and how it relates to the statements here.

\section{Tests and communication}\label{sec:tests}
Let $I$ be the column set, and let $H$ denote the system of rows.
Write $P(H)$ for the real polytope
\[
 0\le x_i\le1\quad(i\in I),\qquad
 \sum_{i\in R} x_i=1\quad(R\in H).
\]
We use the usual Chv\'atal--Gomory closure~\cite{Chvatal}.
For a rational polytope $P$, $\cl(P)$ retains the points of $P$
satisfying $f(x)\le\lfloor b\rfloor$ whenever $f$ is integer affine
and $f(x)\le b$ holds on $P$ with $b\in\Q$. We count rounds of
rounding, allowing linear consequences within a round.
Every integral point survives every round.

\subsection{Local rules}
A pattern $a\in\pats_d$ assigns bits on $\dom a\subseteq I$ of
size at most $d$. Let $e_a(x)$ indicate agreement with $a$ and write
$\varnothing$ for the empty pattern. Fix a set $F\subseteq\pats_d$
of exclusions and a current probe $a$. A Boolean vector $x$ is
\emph{allowed on $U$} if
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e_a(x)=1$, including all pins outside $U$,
\item all rows contained in $U$ hold, and
\item $e_c(x)=0$ whenever $c\in F$ and $\dom c\subseteq U$.
\end{enumerate}
Other coordinates have no restrictions. Different local equations may
use different scopes $U$ of size at most $2d$.

\paragraph{Polynomial calculus (PC).}
Choose any field $K$. An admissible input is a formal polynomial
$p\in K[x_i:i\in I]$ whose Boolean evaluation depends only on some
such $U$ and vanishes on all vectors allowed there. A proof may take
linear combinations of earlier lines and multiply an earlier line by
a variable. It rejects if it derives $1$ with total degree at most
$2d$ on every line, including inputs. The rules admit the Boolean
equations, the row equations, pairwise conflicts within each row,
pins, and products of literals encoding exclusions. In all degree
calculations multiplication is formal.

\paragraph{Moment tests.}
For a pair of patterns $i,j$ write $U_{ij}=\dom i\cup\dom j$.
Consider every integer affine identity
\begin{equation}\label{eq:laws}
 \sum_{i,j:\, U_{ij}\subseteq U} c_{ij} e_i(x)e_j(x)=b
\end{equation}
valid on the vectors allowed on a scope $U$ of size at most $2d$.
A matrix $M$ satisfies the local laws if replacing $e_ie_j$ by $M_{ij}$
preserves all these identities. The laws include symmetry, normalization
$M_{\varnothing,\varnothing}=1$, marginalization and zero entries for
inconsistent patterns. The positive test rejects if no entrywise
nonnegative rational matrix satisfying the laws is positive semidefinite.
The integer test rejects if there is no integer matrix satisfying the
laws, with signs unrestricted. The two witnesses may differ. Equivalently, a positive witness can be
specified by integer counts and a common positive denominator, as in
the Lean definitions.

\begin{definition}[Exclusion sharing]\label{def:share}
Start with $F_0=\varnothing$. At each step every member of $F_{t+1}$
must either belong to $F_t$ or be rejected by some test with exclusions
$F_t$. Refutation means rejection of the empty probe at some finite step.
\end{definition}

\begin{definition}[Joint support]\label{def:joint}
For some set $\bad\subseteq\pats_d$ there is a positive-test witness $G$
under $(\bad,\varnothing)$ with $G_{ii}>0$ exactly when $i\notin\bad$.
For every $a\notin\bad$ there is an integer-test witness $Z^a$ under
$(\bad,a)$ such that $Z^a_{ii}\ne0$ implies $G_{ai}>0$.
\end{definition}

\par
\begin{proposition}\label{prop:strong}
Joint support implies feasibility of strong SDP+AIP at level $d$.
\end{proposition}
\begin{proof}
Use Gram vectors $v_i$ of $G$. On a set $S$ of size at most $d$ take
the vectors indexed by assignments to $S$. Non-solutions of internal rows
have zero norm, and distinct assignments are orthogonal. If $T\subseteq S$
and $i$ is on $T$, then $v_i$ equals the sum of the $v_j$ extending $i$
on $S$. Indeed the corresponding scalar identity after taking the inner
product with any $v_h$ is a law on $S\cup\dom h$. The difference belongs
to the span of the Gram vectors, hence is zero. The vector indexed by the empty assignment has
norm one, so this gives consistent nonzero vector families.

For a supported $a$ take the signed weights $Z^a_{ii}$ on each scope.
The laws give total mass one, projection consistency and the unit mass at
$a$ on $\dom a$. They vanish on internally invalid assignments. Each
nonzero weight has $G_{ai}>0$, hence $G_{ii}>0$ by Cauchy--Schwarz.
These are the support and conditioning requirements of
\cite[Section 3.2]{CN}.
\end{proof}

\section{Coupled flows on a sparse graph}\label{sec:graph}
All graphs below are connected and simple, with an arbitrary orientation.
Connectivity ignores orientation. Write $V$ and $E$ for the vertex and
edge sets, $n=|V|$, and $\stars(S)$ for the edges meeting $S\subseteq V$.
We need the following elementary deletion property.

\begin{lemma}\label{lem:graph}
For $d\ge3$ and $n=96d$ there is a graph of maximum degree at most $130$
on $n$ vertices with connected sets $C(S)\subseteq V\setminus S$
for $|S|<8d$, such that
\[
 C(\varnothing)=V,\qquad |C(S)|>2n/3,\qquad
 S\subseteq T\ \Longrightarrow\ C(T)\subseteq C(S).
\]
\end{lemma}
\begin{proof}
Add to a spanning cycle the undirected edges of 64 independent uniform
permutations, deleting loops and repeated edges. For disjoint sets $A,B$
of size $n/6$ the probability that a single permutation sends no element
of $A$ into $B$ is at most $(1-1/6)^{n/6}$ by sampling without replacement.
A union bound over at most $3^n$ ordered pairs gives failure probability
at most $3^n\exp(-64n/36)<1$. Fix a graph in which every two disjoint
sets of these sizes have an edge between them.

After deleting fewer than $n/12$ vertices, any component of size between
$n/6$ and $2n/3$ would have at least $n/6$ vertices in the other components.
If all components are smaller than $n/6$, take a minimal initial union
of components of size at least $n/6$. Its size is less than $n/3$ and again
there is room for a disjoint set of size $n/6$ with no edge to it.
Thus a unique component has more than $2n/3$ vertices. It lies inside
the earlier large component whenever more vertices are deleted. Take
this component as $C(S)$.
\end{proof}

Set $k=48d$ and $q=k+1$. There is one switch $s_v\in\{0,1\}$ at every
vertex and a fixed sink $o$, which also has a switch. For $r\in\{2,q\}$
write $R_r=\Z/r\Z$ and put $t_2=k+1$, $t_q=k$. A state consists of the
switches and edge labels $x^r\in R_r^E$ in each layer. The equations at
$v$ are
\begin{equation}\label{eq:div}
 (\dv x^r)_v=\sum_{e\text{ out of }v} x^r_e-
 \sum_{e\text{ into }v}x^r_e=b^r_v,
 \qquad b^r_v=s_v-t_r\ind_{v=o}\quad\text{in }R_r.
\end{equation}
A vertex is good when both equations hold. The view at $v$ consists of
$s_v$ and both incident stars.

\begin{definition}[Local interpretation]\label{def:owner}
Each column of $H$ has one owner in $V$ and its bit is a function of
that owner's view. For every state a row must hold whenever all owners
of its columns are good. Write $X$ for the resulting Boolean vector and
$O(U)$ for the owners of the columns in $U$.
\end{definition}

The next two sections apply to every such interpretation. A flow with
charge $b$ has a \emph{defect at $g$} when
\[
 \dv x=b-\Big(\sum_v b_v\Big)\ind_g.
\]
This permits a balanced flow, whose defect can be designated anywhere.
A zero-sum demand on a connected set can be routed using only internal
edges, by sending the demand at each vertex along a path to a fixed root
with the appropriate signs. This works over every finite cyclic group.

\begin{definition}\label{def:safe}
A pattern $a$ is safe if some state realizes $a$ with both defects in
$C(S)$, where $S=O(\dom a)$. The two defects may differ. Write
$\safe$ for the safe patterns and $\bad=\pats_d\setminus\safe$.
\end{definition}
The empty pattern is safe by routing both demands to the sink.
Changing charges only inside $C(S)$ permits moving a defect from
$C(S)$ to any prescribed point of $C(S)$ while leaving all edges in
$\stars(S)$ unchanged. Indeed the change of corrected demands is
supported on $C(S)$ and sums to zero there.

\begin{lemma}[Two repairs]\label{lem:repair}
Fix $a\in\safe$ and choose either $r=2$ or $r=q$. One can fix the
switches, an exact flow in the other layer, and values on $\stars(S)$
in layer $r$ such that the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $g\in C(S)$ there exists a flow in layer $r$ with
these star values and defect at $g$.
\item For every $U\subseteq I$ with $|U|\le 2d$, every such flow
with $g\in C(S\cup O(U))$ gives a vector allowed on $U$ under
$(F,a)$ for any $F\subseteq\bad$.
\end{enumerate}
\end{lemma}
\begin{proof}
Begin with a state witnessing safety and keep the switches outside $C(S)$.
Fewer than $n/3<k$ switches have been fixed. The rest can be set to
make the weight $k$ if the exact layer has modulus $q$, or $k+1$ if
it has modulus two. Reroute inside $C(S)$ in each layer as above.
The exact layer now has total demand zero. All pinned views persist.

For (b), every owner in $O(U)$ is good. Moreover, every pattern seen
on a subset of $U$ is safe, since its owners have an intact region
containing $C(S\cup O(U))$ by nesting. The exact layer may designate
its defect at the same vertex. This excludes every visible member of $F$.
\end{proof}

\section{One Fourier calculation for both tests}\label{sec:fourier}
Fix a repair from Lemma~\ref{lem:repair}. Suppress $r$ in $R=R_r$,
$b=b^r$ and the remaining variable flow $x$. Put
$A=\stars(S)$ and denote the prescribed edge values on $A$ by $z$.
All column bits, with the other data fixed, are functions $X_i(x)$
of one incident star.

We work over $\mathbb C$ for positivity, and over an algebraic closure
of a field of characteristic not dividing $r$ for PC. In either case
choose a primitive $r$-th root of unity and write $\chi$ for the
resulting faithful character of $R$. For $\alpha\in R^E$ put
$\chi_\alpha(x)=\chi(\ip{\alpha}{x})$, with the ordinary dot product
over $R$. The characters form a basis for functions on $R^E$ by the
finite geometric series formula, since $r$ is invertible. We use the
convention $f=\sum_\alpha\widehat f(\alpha)\chi_\alpha$.
A function depending only on edges in $D$ has Fourier support on
frequencies vanishing outside $D$, by summing first over the other edges.

\subsection{Consistent phases}
For a vertex potential $p\in R^V$ define $(\nabla p)_{uv}=p_u-p_v$
on $u\to v$. Frequencies are equivalent when their difference is a
gradient. Two characters restrict identically to the circulation group
$Z=\ker\dv$ precisely when their frequencies are equivalent.
One direction follows from
$\ip{\nabla p}{x}=\ip{p}{\dv x}$. For the converse, a difference
annihilating $Z$ agrees with some gradient on a spanning tree, obtained
by propagating potentials from the root. The remaining difference is
zero on tree edges and must vanish on each other edge by its fundamental
cycle. Faithfulness of $\chi$ makes this argument valid for composite $r$.

Call $\alpha$ local if its support lies in $\stars(S\cup T)$ for some
$|T|\le 2d$. For equivalent local $\alpha,\beta$ there is a unique
potential $p_{\alpha\beta}$ with
\[
 \nabla p_{\alpha\beta}=\alpha-\beta,
 \qquad |\{v:p_{\alpha\beta}(v)=0\}|>2n/3.
\]
Indeed, for witnessing sets $T_\alpha,T_\beta$ the gradient vanishes
on internal edges of $C(S\cup T_\alpha\cup T_\beta)$, since the total
number of deleted vertices is at most $5d$. Subtract the constant
there. Uniqueness follows because two potentials with the same gradient
differ by a constant and their zero sets intersect. Three such zero
sets also intersect, so
\[
 p_{\alpha\beta}+p_{\beta\gamma}=p_{\alpha\gamma}
\]
within each class. Choose a local representative $\rho$ in each class
meeting the local set and put
$w_\alpha=\chi(\ip{p_{\alpha\rho}}{b})$.
Thus $w_\alpha/w_\beta=\chi(\ip{p_{\alpha\beta}}{b})$.
In particular the ratio is unchanged by a common frequency shift
whenever the shifted frequencies remain local.

For functions with local spectrum define the class coordinate
\[
 D_J(f)=\sum_{\alpha\in J}\widehat f(\alpha)w_\alpha
\]
where only local frequencies contribute. For $g\in C(S)$ let
$Y_g$ be the set of flows with defect at $g$, before imposing $z$.
It is a translate of $Z$.

\begin{lemma}\label{lem:class}
Suppose $f$ depends only on $\stars(S\cup T)$, $|T|\le 2d$, and
$g\in C(S\cup T)$. On $Y_g$, all characters in one class contributing
to $f$ are proportional with ratios $w_\alpha/w_\beta$. If $f$ vanishes
on $Y_g$ then every $D_J(f)$ vanishes.
\end{lemma}
\begin{proof}
Use the same $T$ for both frequencies. Their normalized potential
vanishes at $g$, so pairing with the corrected demand gives
$\ip{p_{\alpha\beta}}{b}$. Characters from distinct classes restrict to
distinct characters on $Z$ after translating and rescaling. They are
linearly independent by orthogonality. Here $|Z|$ divides $r^{|E|}$,
so it is invertible in the chosen field.
\end{proof}

\subsection{Polynomial calculus}
\begin{proposition}\label{prop:pc}
No PC test rejects a safe probe with $F\subseteq\bad$.
\end{proposition}
\begin{proof}
Use the binary repair ($r=2$ for the layer retaining a defect) in
characteristic different from two and use $r=q$ in characteristic two.
Extending scalars preserves a refutation. Put $B(x)=\ind_{x|_A=z}$.
Map a degree-$2d$ or lower polynomial $p$ linearly to the coordinates
$D_J(B\,p(X))$. They are defined since each monomial uses at most
$2d$ owners, even if the whole line has many more.

For an input on $U$ the Boolean evaluation depends only on the stars
of $O(U)$. By Lemma~\ref{lem:repair} the masked evaluation vanishes
on $Y_g$ for $g\in C(S\cup O(U))$. Lemma~\ref{lem:class} kills all
its coordinates. Conversely the mask $B$ is nonzero at some point of
$Y_g$ for $g\in C(S)$, and the proportionality in that lemma shows
that the coordinates of $1$ cannot all be zero.

It remains to check multiplication. For a nonzero line $p$ multiplied
by a variable within the degree bound, $\deg p\le2d-1$. Each frequency
in $B\,p(X)$ lies on the pinned stars and at most $2d-1$ additional
stars. Multiplication by $X_i$ is a linear combination of shifts by
frequencies supported on its owner's star. Each shift maps a class
into a single class. On the contributing frequencies in that class
the weights change by a common nonzero factor, by the shift invariance
of the ratio. Thus every zero class sum stays zero under each shift
and under their linear combination. Linear combinations of proof
lines also preserve vanishing. This excludes a derivation of $1$.
\end{proof}

\subsection{Positive matrices and signed integer witnesses}
For a complex function $f$ depending on $\stars(S\cup T)$ with
$|T|\le2d$, use the uniform average over
$Y_g(z)=\{x\in Y_g:x|_A=z\}$, for $g\in C(S\cup T)$.
Changing $g$ within this region induces a bijection by adding a fixed
flow supported on its internal edges. This preserves $f$ and the
prescribed edges. The average is independent of the witnessing set
$T$ as well, since two choices have a common possible defect in the
region for their union. The cardinality $m_r=|Y_g(z)|$ is positive
and independent of $g\in C(S)$. Indeed these sets are cosets of the
subgroup of circulations zero on $A$. In particular $m_r\mid r^{|E|}$.

For $i\in\pats_d$ put $f_i(x)=B(x)e_i(X(x))$. Define $M^r_{ij}$ by
averaging $e_i(X)e_j(X)$ on $Y_g(z)$ with
$g\in C(S\cup O(U_{ij}))$. Entries are nonnegative rationals with
denominator dividing $m_r$. In any law~\eqref{eq:laws} one may use
the same $g\in C(S\cup O(U))$ for every term, by nesting.
Lemma~\ref{lem:repair} proves the law pointwise on this set of flows.

\begin{lemma}\label{lem:gram}
The matrix $M^r$ is positive semidefinite.
\end{lemma}
\begin{proof}
A single defect need not work for the whole matrix. For the entry $i,j$
choose $g$ as above. With $\chi$ now complex and unitary, expand
\[
 M^r_{ij}=\frac{|Z|}{m_r}\,
  \E_{x\in Y_g} f_i(x)\overline{f_j(x)}.
\]
The mask occurs twice and equals its own square. For frequencies
$\alpha,\beta$ of $f_i,f_j$, respectively, the average of
$\chi_\alpha\overline{\chi_\beta}$ vanishes across distinct classes.
Within a class it equals $w_\alpha\overline{w_\beta}$, because both
frequencies are supported on the stars used to choose $g$.
Consequently
\[
 M^r_{ij}=\frac{|Z|}{m_r}\sum_J
   D_J(f_i)\overline{D_J(f_j)} .
\]
These coordinates are common to all entries. This gives a Gram
representation and the matrix is real by construction.
\end{proof}

\begin{proposition}\label{prop:survives}
Every local interpretation satisfies Theorem~\ref{thm:main}(ii)--(iii).
\end{proposition}
\begin{proof}
For each safe $a$ use both repairs with the maximal forbidden set
$\bad$. Write $X^a_r=m_r M^r$ for the resulting integer count matrices,
where $m_r$ may depend on $a$. They satisfy the laws with right sides
multiplied by $m_r$. Since $m_2$ and $m_q$ are coprime there are
integers $u,v$ with $u m_2+v m_q=1$. Then
\[
 Z^a=uX^a_2+vX^a_q
\]
satisfies the integer test. Either normalized matrix passes the
positive test. These witnesses also work with any $F\subseteq\bad$,
since every law for $F$ is valid with the additional exclusions.
Together with Proposition~\ref{prop:pc} this shows inductively that
$F_t\subseteq\bad$ at every step. The empty pattern is safe.

For joint support, sum $X^a_r$ over all safe $a$ and both $r$, dividing
by the sum of their masses. Each summand satisfies the unpinned laws
with its own scaling. The resulting matrix $G$ is positive semidefinite
and nonnegative. Every unsafe diagonal vanishes, and each safe diagonal
is positive by its own pinned summands. If $Z^a_{ii}\ne0$, one of the
two count matrices for $a$ has positive $ii$ entry. Its $ai$ entry is
the same by the pins, so $G_{ai}>0$. Apply Proposition~\ref{prop:strong}.
\end{proof}

\subsection{Conditioning once more}
The construction also permits a joint-support check at each probe.
This uses the spare capacity of the graph. The Lean statement in
Section~\ref{sec:lean} includes this extension.

\begin{corollary}\label{cor:condition}
Even if a probe $a$ can be rejected for failure of joint support
in the presence of its pins and the current exclusions, no finite
history refutes the instance. Here the positive matrix is required
under $(F,a)$, and each supported $i$ needs an integer matrix with
both $a$ and $i$ pinned, with nonzero diagonal entries only at $j$
with positive $ij$ entry in the positive matrix.
\end{corollary}
\begin{proof}
Fix a safe $a$ and $F\subseteq\bad$. Use all patterns $i$ of width
at most $d$ for which $a$ and $i$ are jointly realizable with both
defects in $C(O(\dom a\cup\dom i))$. This family contains the empty
pattern. For these double pins the proof of Lemma~\ref{lem:repair}
still applies. There are at most $2d$ pinned owners, and adding two
frequency supports costs at most another $4d$, below $8d$.
The moment construction therefore gives both count matrices under
the double pins. Their B\'ezout combination gives the required signed
matrix for $i$.

Sum all these count matrices and normalize as before, retaining
the pins $a$. A positive diagonal at $j$ in this sum has a witnessing
state with both defects in the region for the double pins and
$O(\dom j)$. By nesting this witnesses joint realizability of $a,j$,
so the family includes every supported $j$. For any $i$ in the family,
a nonzero signed diagonal at $j$ again forces a positive $ij$ entry
in the sum. The induction excluding rejection of safe probes is
unchanged.
\end{proof}

\section{A binary compilation into regular exact cover}\label{sec:encoding}

We now construct a local interpretation for which the fractional
relaxation reveals the two modular totals after one CG round. The
details matter because the cuts must act on columns that are actually
present. All final rows are positive exact-one triples.
We first describe the desired local tables and then implement their
linear equations by triples.

\subsection{Splitting a star}
To keep the tables small, replace each vertex of degree $h$ by a path
of $h$ sites, one incident old edge per site, directing path edges
forward. Assign its switch and any sink demand to the first site.
All sites of a path have the same original owner. For a good original
vertex the path flows are obtained successively from the equations at
the sites. At the final site the equation holds because the original
vertex equation holds. In detail the outgoing path value at a site is
the incoming path value plus its charge minus the signed contribution
of its old edge, with the missing boundary values set to zero.
Thus every path value is a function of one original view. For an
inconsistent view the same recursion defines the internal values.

Write $v$ for a site in the rest of the construction and $s_v$ for
its switch or the fixed value zero. Let $t_{v,r}$ be the least
nonnegative residue of $t_r$ at the sink site, and zero elsewhere.
Write $\sigma_{ve}\in\{1,-1\}$ for the incidence sign. The number of
sites is $2|E|=\Theta(d)$, and each site has degree at most three.

\subsection{Digit equations}
Fix a layer $r$ and put $w=1+\lfloor\log_2 r\rfloor$. For each edge
introduce a shared word $X_e=\sum_{j=0}^{w-1}2^j X_{e,j}$, with a
local copy of its digits at each endpoint. One endpoint owns the shared
word. In the intended interpretation it is the canonical representative
of the residue. An old edge is visible at both original owners. The
site equation at a good vertex has the exact integer lift
\begin{equation}\label{eq:lift}
 \sum_{e\ni v}\sigma_{ve}X_e-s_v+t_{v,r}=r M_{v,r}.
\end{equation}
Since the degree is at most three, $|M_{v,r}|\le4$. Use one-hot
indicators for the nine possible quotients, shared across the digits
of this site and layer. A categorical variable always denotes the
integer-weighted sum of its indicators.

For a nonnegative integer $u$ let $[u]_j$ denote its $j$th binary digit.
Use one-hot carries in $[-9,9]\cap\Z$, taking $C_0=C_w=0$ as constants.
At digit $j$ impose the finite table
\begin{equation}\label{eq:digit}
 \underbrace{\sum_{e\ni v}\sigma_{ve}X_{e,j}
 -\ind_{j=0}s_v+[t_{v,r}]_j-[r]_jM_{v,r}}_{a_j}
 + C_j=2C_{j+1}.
\end{equation}
The switch at its site is one shared bit for both layers. The table
uses only fields appearing in the equation, with the quotient included
even for zero multiplier. The number of tuples is bounded by an absolute
constant.

\begin{lemma}\label{lem:digits}
Every good view supplies legal tuples at all its digits. At real
values satisfying the digit equations, the lift~\eqref{eq:lift} holds.
\end{lemma}
\begin{proof}
On the intended words $\sum_{j<w}2^ja_j=0$ by~\eqref{eq:lift}.
The sum over $i<j$ is divisible by $2^j$ since the remaining terms are.
Take $C_j=2^{-j}\sum_{i<j}2^ia_i$. These integers satisfy
\eqref{eq:digit} and both boundary conditions. As $|a_j|\le9$,
induction gives $|C_j|\le9$. Conversely, multiplying~\eqref{eq:digit}
by $2^j$ and summing cancels all carries over the reals. The word
length includes the leading bit of the modulus itself. Additional
noncanonical words do not affect this linear implication.
\end{proof}

For each allowed tuple put a selector bit in the instance. Require
the selectors in a table to sum to one. For each binary field use the
sum of selectors assigning it one as its marginal. For each categorical
field use one marginal per category. Require each marginal to equal the
corresponding named bit, including across tables that share the field.
Impose unit sum for each categorical variable as well.
At any real solution of these equations, weighting the tuple identities
by their selectors gives~\eqref{eq:digit} by linearity. On a good
view the selected tuple is determined by the digits and the preceding
lemma. Each normalization list is nonempty. For instance at any
individual original vertex one can realize a good view by choosing an
incident edge to meet each prescribed demand.

\subsection{Implementing the linear equations}
Here $(a,b,c)$ denotes the row $a+b+c=1$. Give each original vertex
two zero names $z,z'$ and three fresh bits $a,b,e$, with rows
\begin{equation}\label{eq:zero}
 (a,b,z),\qquad(a,b,z'),\qquad(z,z',e).
\end{equation}
Use $a=e=1$ and the other bits zero in the interpretation. At any
fractional point $z=z'$ and $2z\le1$, so a single rounding gives
$z=z'=0$ using the lower bounds. All vertices can do this in parallel.

For a named bit $b$ use a fresh complement $\bar b$ and the row
$(b,\bar b,z)$ at its owner. To copy an edge bit to a fresh name $c$
at the other endpoint, impose $(c,\bar b,z_{\rm local})$. Once the
zeros are fixed these rows force equality of the copies.
A list sum is built by binary additions. For a prefix $p$ and next bit
$a$ use fresh $y,u$ and rows
\[
 (p,a,y),\qquad(u,y,z).
\]
They give $u=p+a$. Start with the first entry and require the final
sum $l$ to equal one by $(l,z,z')$, or to equal $b$ by
$(l,\bar b,z)$. For an empty marginal impose $(\bar b,z,z')$.
All names within a row are distinct. Singleton lists need no addition.
Use fresh auxiliary names for each computation. On a good view, the
lists consist of mutually exclusive indicators, so the prefixes and
their complements are Boolean.

The columns defined at a vertex depend only on its view. Even on
bad views, shared edge digits are read directly and internal path
values follow the recursion. One can give any remaining undefined
local bits fixed default values on bad views. A copy row crossing
two owners holds whenever both are good. Every other row depends on
one owner. This proves local correctness before regularization.
The total number of rows is $O(d\log d)$ because every digit uses
boundedly many fields and tuples. There are also $\Omega(d\log d)$
rows from the copies in the large layer.

\subsection{Making every column a distinct triple}\label{sec:ports}
Triplicate each row with separate labels. For a bit with $u\ge1$
occurrences before triplication, make $3u$ ports, one per new occurrence,
numbered cyclically from $0$. Introduce groups of three consecutive
ports starting at $3j$ and at $3j+1$ for $0\le j<u$, with indices
modulo $3u$. Each group has private internal columns $x,a,b,c,e$.
For its ordered ports $p_1,p_2,p_3$ add the six rows
\begin{equation}\label{eq:ports}
\begin{array}{lll}
(p_1,x,a), &(p_2,x,b), &(p_3,x,c),\\
(a,b,e), &(a,c,e), &(b,c,e).
\end{array}
\end{equation}
For $u=1$ keep both groups with distinct internal columns and labels.
Discard unused bits.

\begin{lemma}\label{lem:ports}
The resulting system is a local interpretation with distinct columns
of weight three and three columns per row. Over the reals its equations
force all ports of a given original bit to agree.
\end{lemma}
\begin{proof}
Subtracting the last three rows gives $a=b=c$, and then the first
three give $p_1=p_2=p_3$. The shifted groups link consecutive unshifted
groups cyclically. Set each port to its original bit $p$ and take
$(x,a,b,c,e)=(1-p,0,0,0,1)$ at the same owner. The new internal rows
always hold. External rows retain the interpretation just proved.

Each port occurs in one external and two internal rows, once in each
partition. Each internal column has degree three. Two ports are
distinguished by an internal row containing only one port. Internal
columns have no external rows, and their five supports in a group
are distinct by inspection. Different groups have disjoint internal
row labels. Each original occurrence contributes three ports and ten
internal columns. Thus the blowup is linear.
\end{proof}

\section{Two rounds on the incidence system}\label{sec:cut}
\begin{proposition}\label{prop:cuts}
For the system $H$ produced in Section~\ref{sec:encoding},
$\cl(\cl(P(H)))=\varnothing$.
\end{proposition}
\begin{proof}
Choose one representative port for each old bit, once and for all.
Lemma~\ref{lem:ports} recovers every pre-regularization equation on
$P(H)$. Thus the cuts from~\eqref{eq:zero} apply in parallel to the
representative ports. On $\cl(P(H))$ the zero names vanish, so
complements, copies, list sums and marginals have their declared linear
values. In particular every equation~\eqref{eq:lift} holds.

Let $T$ be the sum of the $2k$ switch representatives. Sum the lifts over
the sites separately for each layer. Every edge word cancels with the
identical word at the other endpoint, including all path edges.
Define
\[
 A_r=\sum_v M_{v,r}+\frac{t_r-\sum_v t_{v,r}}{r}.
\]
Each $A_r$ is integer affine in actual columns. The constant term
accounts for the choice of a canonical sink residue. With $A=A_2$,
$B=A_q$, the two identities on the first closure are
\begin{equation}\label{eq:global}
 T+2A=k+1,\qquad T+qB=k,\qquad 0\le T\le 2k.
\end{equation}
Multiply the first equality by $q$ and the second by $1-q$.
Writing $W=A-\frac{q-1}{2}B$ gives
\[
 T+2q W=k+q,\qquad
 0<\frac{q-k}{2q}\le W\le\frac{k+q}{2q}<1.
\]
The coefficients of $W$ are integral because $q$ is odd. The upper
bounds on $W$ and $-W$ round simultaneously to $W\le0$ and $W\ge1$
in the second round.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the graph of Lemma~\ref{lem:graph} with the two layers
of~\eqref{eq:div}. By Section~\ref{sec:encoding} and
Lemma~\ref{lem:ports}, the system is regular, has distinct triples,
and has $\Theta(d\log d)$ columns. The same columns carry the local
interpretation required by Proposition~\ref{prop:survives} and the cuts
of Proposition~\ref{prop:cuts}. The latter exclude an exact cover.
\end{proof}

\paragraph{Where the parameters enter.}
The graph argument uses large components for unions of a pin set and
two frequency supports, each supported on a bounded number of stars.
The logarithmic cost comes from the odd alphabet, chosen large enough
to turn one modular equation into a unique total in $[0,2k]$.
With a fixed odd modulus and increasing $k$, both $k$ and $k+q$ lie in
that interval and have opposite parity. The two demands would then
be simultaneously feasible. Thus this particular count argument
cannot simply fix the alphabet to remove the logarithm.

\section{Verification and scope}\label{sec:lean}
Theorem~\ref{thm:main} is checked end to end in Lean~4. The theorem
\texttt{coupled\_flow\_barrier} in CSLib Frontier~\cite{FrontierRank}
states that for every $d\ge1$ there are a finite column set $I$ and rows
$H$ with
\[
 |I|=39\bigl(6\,000\,000\,d\,(\lfloor\log_2(2(48d+1))\rfloor+2)+96d\bigr)=\Theta(d\log d)
\]
such that $H$ consists of distinct triples with every element in three
of them, has no exact cover, has an empty second Chv\'atal--Gomory
closure, and satisfies the predicates \texttt{SurvivesConditioning},
\texttt{Joint} and \texttt{Strong} at width $d$. The verification files
\texttt{Check.lean}, \texttt{verify.sh} and \texttt{check.py} are
available at \url{https://mrlzla.github.io/papers/coupled-flow/}.
\texttt{Check.lean} restates this theorem in full, checks it against
the library and unfolds the predicate \texttt{Strong}. The proof depends only on the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The mathematical
proof above is independent of the software. The formal statement
corresponds to Theorem~\ref{thm:main} as follows.
\begin{itemize}
\item \texttt{relaxation} is $P(H)$, and \texttt{roundCG} is the closure
of Section~\ref{sec:tests} on sets of real points. A point survives a
round if $f(x)\le z$ whenever $f$ is an integer linear form, $nf\le b$
holds on the previous set with $n>0$, and $b<n(z+1)$. No syntactic
cutting-planes derivation is constructed.
\item \texttt{Survives} is Definition~\ref{def:share}. A probe may use
polynomial calculus of degree at most $2d$ over a field chosen for that
probe, a positive moment witness written with integer counts and a
common positive denominator, or a signed integer witness.
\texttt{SurvivesConditioning} also allows the rejection of
Corollary~\ref{cor:condition}, and Lean proves that it implies
\texttt{Survives}.
\item \texttt{Joint} is Definition~\ref{def:joint}. \texttt{Strong} is
strong SDP+AIP at level $d$ as defined by Chan and Ng~\cite[Section 3.2]{CN},
with vectors and integer weights indexed by partial assignments on at most
$d$ columns, and Lean proves Proposition~\ref{prop:strong} in this form.
It also records the facts used in the proof: inner products are
nonnegative and depend only on the joint indicator of a pair, and every
nonzero conditioned weight at $i$ has $\langle v_a,v_i\rangle>0$.
The comparison of \texttt{Strong} with the definition of Chan and Ng is
not formalized.
\item The formal proof uses a variant of Lemma~\ref{lem:graph}. The
board has $96d$ vertices, connected regions after deleting fewer than
$16d$ vertices and at most $10\,000\,d$ directed edges. It comes from a
random map of bounded outdegree. Lemma~\ref{lem:graph} itself, with its
degree bound $130$, is proved only on paper.
\end{itemize}
The binary encoding, the port gadget, the count of columns, the local
interpretation, the conditioning argument and the two rounds of
Section~\ref{sec:cut} are all part of the formal proof. The formal
theorem also covers $d=1$ and $d=2$. The Lean development was merged
into CSLib Frontier on 16 December 2026. The citation pins the checked
commit; its Lean files are unchanged in the merge commit.

As a finite check of the gadgets, \texttt{check.py} builds the two
layers on a four-vertex cycle, splits the stars, and tests all 64
choices of the switches and a common designated defect. For two
choices, one balancing each layer, it also builds all 374,088
regularized triples and checks incidence, distinctness and local
correctness. This checks a small compiler example outside the graph
parameters of Lemma~\ref{lem:graph}.

\paragraph{Acknowledgments and tool use.}
The Lean proofs build on CSLib Frontier, including Vincent Palma's
polynomial-calculus definitions and Samuel Schlesinger's invariant lemma,
as well as CSLib~\cite{CSLib} and Mathlib~\cite{Mathlib}. The earlier grid
compiler used Edward Lockhart's cyclic regularization. The port
construction in Section~\ref{sec:ports} uses different equations.
OpenAI Codex and Google Antigravity were used extensively to develop
the construction and proofs, write and check Lean and Python code,
search the literature, and draft and revise this manuscript. Anthropic
Claude Code was used to revise Section~\ref{sec:lean} and to rerun the
Lean checks.

\end{document}